\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.32in,textheight=8.86in,top=1.08in,headheight=20pt,headsep=15pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{13384F}
\definecolor{teal}{HTML}{006858}
\definecolor{ruleblue}{HTML}{94B2B5}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Adaptive Matrix Products at the Spiked GOE Transition},pdfauthor={Joshua Nunley}}
\makeatletter
\newcommand{\spikehead}[1]{\vbox{\hbox to\textwidth{\sffamily\small\color{ink}#1}\vskip5pt{\color{ruleblue}\hrule height .45pt}}}
\def\ps@running{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\spikehead{Adaptive Matrix Products at the Spiked GOE Transition\hfil\color{teal}\bfseries\thepage}}
\def\@evenhead{\spikehead{\color{teal}\bfseries\thepage\hfil\color{ink}\mdseries Joshua Nunley}}}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -.7ex minus -.2ex}{1.1ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.95ex plus -.6ex minus -.2ex}{.75ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\KL}{D_{\mathrm{KL}}}

\newcommand{\1}{\mathbf 1}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}

\allowdisplaybreaks[1]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\pr}{\operatorname{pr}}

\newcommand{\ph}{\overline\Phi}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Adaptive Matrix Products at the\\[4pt]Spiked GOE Transition\par}
\vspace{10pt}
{\large Joshua Nunley\par}
\end{center}
\vspace{3pt}
\begingroup\small\noindent
{\sffamily\bfseries\color{teal}Abstract}\enspace
At the spectral transition a rank-one spike is hard to estimate even with the entire matrix in hand. How many matrix products recover a given fraction of the available information? For a Gaussian orthogonal ensemble of dimension $d$ with spike strength $1+s d^{-1/3}$, we characterize the optimal estimation and testing curves at $t d^{1/3}$ exact products. The limits are values of a partially observed diffusion. The comparison allows arbitrary randomized adaptive queries and controls both mean squared overlap and every positive threshold on the $d^{-1/3}$ scale. Each additional positive interval of time strictly increases all three values, including testing power at every interior level. Thus a diverging multiple of $d^{1/3}$ products is necessary and sufficient to match full-data estimation or to test consistently. The proof integrates out an initial Gaussian vector whose total energy need not vanish. Strict improvement comes from a rare observable event on a fresh direction.
\par\endgroup
\medskip
\section{A decision problem at the spectral edge}\label{sec:model}

Consider a single matrix
\[
 M=W+\lambda vv^\top,\qquad \|v\|=1,\qquad
 \lambda=1+s_d/L,\qquad L=d^{1/3},\qquad s_d\longrightarrow s\in\R .
\]
The upper triangular entries of $W$ are independent centered normals, of variance $1/d$ off the diagonal and $2/d$ on it. The direction $v$ is uniform on the sphere, independently of $W$. We know the strength. A query with any $x$ returns $Mx$. We allow at most $T$ such products, arbitrary measurable adaptation, independent randomization and unlimited other computation. All random inputs and decisions may be taken on standard Borel spaces.

An estimate is a unit vector $q$ chosen at the end. We measure its performance by the mean of $D_d=L(q^\top v)^2$ or by $\PP(D_d>z)$ for any fixed $z>0$. For testing, the null matrix is $W$ alone. We maximize rejection probability under the spike at fixed null rejection probability at most $p\in(0,1)$. Write $\mathcal U_d(T),\mathcal V_d(T,z),\mathcal B_d(T,p)$ for the three suprema in this order. Each is unchanged if we take the worst performance over unit signals before optimizing. Indeed averaging bounds the worst case from above, and applying a Haar rotation before the algorithm and undoing it afterwards makes the average attainable uniformly. The same reasoning holds with all entries given.

Why should the budget scale $L$ lead to a control problem? A direction obtained by taking one product and discarding the previously exposed components still has a noisy, unobserved correlation with $v$. Repeating this procedure both accumulates noise and depletes the part of $v$ yet to be explored. One could instead start several such sequences, mix their directions and decide from the replies which combinations to pursue. At the transition the random fluctuations, depletion and the information on which to base these decisions all persist.

\subsection{The limiting experiment}

For $t>0$ choose any finite dimension $m\ge1$ and any deterministic finite partition of $[0,t]$. On each interval choose a constant unit vector $u\in\R^m$ from the observations up to its left endpoint and a private random seed. Under the alternative start at $X=0$, $P=0$, $Y=0$, and run
\begin{equation}\label{eq:control}
 \begin{aligned}
 b&=u^\top X,&
 \dd X&=(s-P)b u\,\dd r+u\,\dd G,&
 \dd P&=b^2\,\dd r,\\
 &&\dd Y&=bX\,\dd r+\dd W', &&
 \end{aligned}
\end{equation}
where $G,W'$ are independent standard Brownian motions of dimensions one and $m$, independent of the seed. Only $Y$ is observed. Under the null, $Y=W'$. At time $t$ choose from the seed and observed path a test or an $L^2[0,t]$ function $f$ of norm at most one, with reward
\begin{equation}\label{eq:reward}
             D=\left(\int_0^t f(r)b(r)\,\dd r\right)^2\le P_t .
\end{equation}
The coefficient at any earlier time may use the entire observation path. This corresponds to combining the queried vectors after the last reply. The values $U_s(t),V_s(t,z),B_s(t,p)$ are the suprema of $\E D$, $\PP(D>z)$ and level-$p$ power in this experiment, including the choices of dimension and partition. At $t=0$ set them to $0,0,p$.

\begin{theorem}[Adaptive comparison]\label{th:limit}
If $T/L\to t<\infty$, then
\[
 \mathcal U_d(T)\to U_s(t),\qquad \mathcal V_d(T,z)\to V_s(t,z),\qquad \mathcal B_d(T,p)\to B_s(t,p).
\]
The limits are jointly continuous in their displayed real parameters on the domains above. Any fixed admissible rule in the limiting experiment at $t>0$ can be implemented to vanishing error in its performance. The upper comparison allows a different algorithm at every dimension.
\end{theorem}

\begin{theorem}[Strict gains]\label{th:gains}
For each $s$, $z>0$ and $0<p<1$, all three values are strictly increasing in $t$ on $[0,\infty)$. Each extension by a fixed positive time gives an improvement bounded below by a positive constant independent of the old rule.
\end{theorem}

\begin{theorem}[Access to the full matrix]\label{th:full}
The full-data optima converge to
\[
 U_s(\infty)=\lim_{t\to\infty} U_s(t)\in(0,\infty),\qquad
 V_s(\infty,z)=\lim_{t\to\infty} V_s(t,z)>0,\qquad B_s(\infty,p)=1 .
\]
For any one of these objectives the difference between the full-data optimum and the optimum with $T$ products tends to zero if and only if $T/L\to\infty$. In this regime one estimate matches the full-data leading eigenline's squared overlap law in total variation and its scaled mean to $o(1)$. Testing with both errors vanishing is possible precisely in the same regime.
\end{theorem}

For example, fix a desired mean strictly between zero and $U_s(\infty)$. The least budget for which the supremal mean reaches that target, divided by $L$, tends to the unique time when $U_s$ equals it. Indeed for every sufficiently small $\eta>0$ the times $\eta$ to either side give strict brackets, which persist after rounding the budgets and taking $d$ large. The same inversion works for either probability with a target strictly between its endpoints.

These are variational formulas. Different objectives can use different policies. We do not identify an optimizer or assume a single sequence of residuals suffices. For instance, taking $m=1$ and $u=1$ gives a hidden scalar driven by $G$ and a noisy observation of its integrated square. Even here an estimator must decide how to combine earlier correlations without knowing their signs.

\subsection{Related results and route to the comparison}

\citet{strict,sea} use deformed Wigner matrices to bound what adaptive products can accomplish in eigenvector approximation and PCA. Orthogonalization also underlies comparisons for general first-order algorithms at fixed iteration counts \citep{gfom}. A close polynomial result is \citet{zhang}, who studies approximation of a sample eigenvector using a polynomial on an independent Gaussian start. The cube-root scale occurs there for pure GOE, while a fixed supercritical spike gives a logarithmic scale. The companion paper \href{https://hexagonmath.org/2612.05510v1}{\emph{Detecting and Estimating a Spike by Adaptive Matrix Products}} studies fixed supercritical strength. Here the target is the latent direction at a moving strength. The proofs allow nonlinear use of all replies and require no results from that manuscript.

The spectral transition with full data has a distinct diffusion theory \citep{rrv,bv}. We use a related tridiagonal quadratic form estimate in Section~\ref{sec:endpoint}. The time in~\eqref{eq:control} instead measures access to the matrix. For testing, see \citet{jo} for subcritical power with full data and \citet{edge} for log determinants at the spectral edge. Our testing question concerns the information available before seeing most columns of the matrix.

Sections~\ref{sec:bounds}--\ref{sec:comparison} prove Theorem~\ref{th:limit}. Each new query can introduce a direction outside the observed span. The initial correlations supplied by all these directions together can have nonvanishing norm, yet their contribution to the observed likelihood vanishes after Gaussian integration. This step permits a direct comparison even for algorithms that change direction every time. In Section~\ref{sec:strict} a fresh direction gives a uniform gain on an observable event. Section~\ref{sec:endpoint} compares to all entries without requiring a lower bound on the top eigenvalue gap.
\section{Bounds uniform in the policy}\label{sec:bounds}

All constants in the finite-time comparison can be taken uniformly for bounded horizons and bounded $s$. The dimension, the partition and the decision functions need no common bound. We use a seed containing all auxiliary randomness, independent of subsequent driving noises.

\begin{lemma}[Energy and change of law]\label{le:energy}
The experiment is well defined. The maximum of $\|X\|$ and the final $P$ have uniformly bounded moments of every fixed order. The true law and the reference obtained by deleting the drifts of $X,Y$ are mutually contiguous uniformly in the policy. Here $P$ is always computed from $X$, and contiguity means that along any sequence, events of probability tending to zero for one law have probability tending to zero for the other.
\end{lemma}
\begin{proof}
Solve on successive control intervals up to exit from balls by local Lipschitz continuity. It\^o's formula gives
\begin{equation}\label{eq:energy}
 \|X_r\|^2=r+2sP_r-P_r^2+2N_r,\qquad
 N_r=\int_0^r b\,\dd G,\qquad [N]_r=P_r .
\end{equation}
At a first hit of $P=x$ by time $t$ we need $2N\ge x^2-2sx-t$. The exponential martingale inequality up to bracket $x$ bounds this probability by $\exp(-c x^3)$ for large $x$. With bounded bracket the same inequality controls the maximum of $|N|$. More explicitly, $\PP(\sup |N|>y,\,P_t\le y)\le2e^{-y/2}$ for the stopped process. The bounds are independent of the localization radius. They preclude explosion and give the claimed moments. Under the reference, $\int u\,\dd G$ has trace bracket $r$ and $P_t\le t\sup\|X\|^2$, so the martingale maximal moment bounds give the same moment conclusion.

Up to exit from $\|X\|+P\le R$, change the drifts of the scalar and vector drivers by $(s-P)b$ and $bX$. Girsanov's theorem gives likelihoods in both directions with second moments bounded by a constant depending on $R$ and the parameter bounds. Indeed their squared shift norms are bounded independently of dimension. Both exit probabilities go to zero uniformly as $R\to\infty$. This proves the assertion on the joint records $(X,Y,\text{seed})$.
\end{proof}

\begin{lemma}[Spreading and small balls]\label{le:small}
Uniformly over policies,
\[
    \lim_{\eta\downarrow0}\sup\PP(|D-z|\le\eta)=0\quad(z>0),
    \qquad \inf\PP(P_t\le h)>0\quad(h>0).
\]
The first assertion is uniform for $z$ in compact subsets of $(0,\infty)$. At a fixed interior level every test misses with probability bounded away from zero.
\end{lemma}
\begin{proof}
Under the reference, condition on the observation path and seed. The signed integral in~\eqref{eq:reward} is centered Gaussian, possibly degenerate. The densities of centered normals of arbitrary positive variance are uniformly bounded outside every neighborhood of the origin. This proves the first assertion by Lemma~\ref{le:energy}. The test assertion follows directly by transferring the event of nonrejection from the reference.

For the other assertion, the conditional random element $b$ in $L^2[0,t]$ is Gaussian with covariance $KK^*$, where
\[
 K(r,w)=\1_{\{w<r\}}u(r)^\top u(w).
\]
We need a uniform bound on its tail energy. Divide time into $j$ equal blocks and delete the diagonal blocks of $K$. In the remaining blocks project $u$ onto the first $k$ eigenvectors of $C=\int uu^\top$ (keep all if $m<k$). The resulting operator has rank at most $jk$ by considering the output blocks separately. The squared Hilbert--Schmidt error is at most
\[
 \frac{t^2}{2j}+\frac12\sum_{\ell>k}\lambda_\ell(C)^2
 \ \le\ \frac{t^2}{2j}+\frac{t^2}{2(k+1)} .
\]
Indeed integrate the squared discarded inner product over the full square, use symmetry and $\tr C=t$. Thus the sum of the covariance eigenvalues beyond $jk$ is at most $h/4$ for suitable $j,k$. With probability at least $1/2$ the associated squared norm is at most $h/2$. Independently, the leading $jk$ standard normal coefficients can all be made small enough with uniformly positive probability since the total variance is at most $t^2/2$. Apply Lemma~\ref{le:energy} to transfer this lower bound.
\end{proof}

\lead{Comparing laws with the same observations.}
We give details of a convention used repeatedly below. Work on records consisting of the seed, hidden driving noises and observations. For a fixed record the controls coincide, even at discontinuities. Recompute the two hidden states recursively on this record. When observations have identity noise and predictable drifts $h,\tilde h$, the relative entropy of the first law from the second is
\begin{equation}\label{eq:kl}
          \tfrac12\E\int\|h-\tilde h\|^2 ,
\end{equation}
with a sum in place of the integral for unit Gaussian observations. This follows from the Gaussian chain rule or Girsanov, conditioning first on the seed and the hidden drivers. In continuous time the state on each interval is a function of its initial state, chosen axis and hidden driver there. Thus with the latter fixed the observation drift is still nonanticipating in the observed path. We apply this formula with bounded drifts. One may stop the two comparisons at a common exit time computed on the record and use zero drifts thereafter. Pinsker's inequality then controls total variation and transfers the probability of exit, since the stopped and original records agree up to exit. Equivalently one can first clip state arguments to balls and remove clipping using tightness. For rewards that are different functions of the record we also control their discrepancy on the same record. This procedure avoids any approximation of a decision function by a continuous one.
\section{From matrix products to Gaussian observations}\label{sec:exposure}

Write $\delta=L^{-1}$, so $d=\delta^{-3}$, and first suppose $T\delta\to t>0$. Orthogonalize each query against preceding queries, normalize and pad the list to length $T$. Exact products determine the replies in the original coordinates, including for dependent queries.

\subsection{The exposed subspace}

Let $Q$ be the span of previous queries and $S$ the span of queries and replies. The active space is $S\ominus Q$. If the next query has any component off $S$, adjoin the whole normalized component to $S$ before proceeding. In an orthonormal frame of the resulting active space write
\[
 X=\sqrt{\delta d}\,\pr_{S\ominus Q}v,\quad P=\delta^{-1}\|\pr_Q v\|^2,\quad
 p_S=\|\pr_S v\|^2=\delta P+\delta^2\|X\|^2 .
\]
Here $\pr$ denotes orthogonal projection and vectors in the active space are identified with their coordinates. The direction of the query in this frame is $u$. Put $b=u^\top X$ and $\beta=b/\sqrt\delta$. Thus $\sqrt d$ times the spike coordinate of the query is $\beta$. On this date $P$ increases by $\delta b^2$.

Given the history and the hidden coordinates exposed so far, the remaining signal direction is uniform off $S$. Given the entire signal, the unqueried compression of the noise is fresh GOE with the original variance convention. To check these statements inductively, in a frame beginning with the new query in $Q^\perp$ the Gaussian column is independent of its complementary minor. The chosen frame is fixed by the past. Its entries along $Q$ in the full reply are already known by symmetry. The remaining signal enters the new column only through a vector shift in $S^\perp$. The joint law of that part of the column and the remaining signal is invariant under common rotations there. Revealing the column direction and the signal coordinate along it leaves the same uniform law on the smaller complement. The induction starts with the independent spherical prior and GOE. An external query enlargement is just a spherical coordinate revealed in this induction.

Standardize the reply by $\sqrt d$, with an extra division by $\sqrt2$ on its diagonal. The diagonal and the entries transverse to $u$ in the active space are independent unit-variance normals of respective means
\begin{equation}\label{eq:column}
       \lambda\sqrt\delta\, b^2/\sqrt2,\qquad
       \lambda\sqrt\delta\, b (X-bu).
\end{equation}
Off $S$, write $h=d-\dim S$. In the direction of the remaining signal the standardized column has coordinate $w$, and the squared perpendicular length is $H$, where
\[
 w=g+\lambda\beta\sqrt{1-p_S},\qquad g\sim\N(0,1),\quad H\sim\chi^2_{h-1}.
\]
These noises and the preceding entry noises are independent. The observable off-space features are length squared $A=H+w^2$ and direction. The direction is uniform independently of the scalar draws. Append this new residual direction in place of the queried line, leaving its active orthogonal complement fixed. The new scaled coordinate on that line is
\begin{equation}\label{eq:exact}
             b'=\sqrt{\delta d(1-p_S)}\,w/\sqrt A .
\end{equation}
Thus a frame can be maintained as an isometry from abstract active coordinates by sending $u$ to the new direction. No choice of basis involving the signal is observable.

\subsection{A uniform energy estimate}

Let $E=\|X\|^2$ for active coordinates only. For every fixed positive integer $k$, uniformly in all queries, $\E E^k$ stays bounded, the maximum energy is tight, and the final $P$ has bounded $k$th moment. Here and below tightness includes intermediate enlargements.

Indeed a fresh spherical addition has conditional $2j$th moment $O_j(\delta^j)$ by the coordinate moments on a sphere of dimension $d-O(T)$. In~\eqref{eq:exact} bound the denominator below by $\sqrt H$. Since $\E(d/H)^j=1+O_j((T+1)/d)$ by the inverse chi-square moments, expansion of the normal power gives
\[
 \E[(b')^{2j}\mid\text{enlarged past}]
 \le (1+C_j\delta)b^{2j}+C_j\delta(1+|b|^{2j-2}).
\]
Expand $(E-b^2+(b')^2)^k$ using $b^2\le E$. The leading terms sum to at most $(1+C_k\delta)E^k$ and the remainder is bounded by $C_k\delta(1+E^{k-1})$. Including the spherical addition gives
$\E[1+E_{\rm next}^k\mid\text{past}]\le(1+C_k\delta)(1+E_{\rm old}^k)$
on each substep. Discounting gives a nonnegative supermartingale and hence the maximal bound. Finally $P=\sum_i\delta b_i^2$ has the asserted moments by the triangle inequality in $L^k$.

For a selected output write $q_i$ for its coefficient on query $i$. Then $\sum_i q_i^2\le1$ and
\begin{equation}\label{eq:readout}
        \sqrt L\,q^\top v=\sum_i\sqrt\delta\,q_i b_i+o_{\PP}(1).
\end{equation}
The active remainder is bounded by $\sqrt\delta\,\|X_{\rm end}\|$ and the external remainder has conditional second moment $O(\delta^2)$ by spherical symmetry. The same bounds in fourth moment and the estimate for $P$ give uniform integrability of $D_d$.

\subsection{One time step per product}

Reserve $m=T$ abstract coordinates, activating the next unused coordinate on each external enlargement. Pre-sample $U\sim\N(0,\delta I_m)$ independently. The following Gaussian experiment starts at $X_1=U,\ P_1=0$. For $i=1,\ldots,T$, with $b_i=u_i^\top X_i$, use
\begin{equation}\label{eq:grid}
 \begin{aligned}
 X_{i+1}&=X_i+u_i\{\delta(s_d-P_i)b_i+\sqrt\delta\,g_i\},&
 P_{i+1}&=P_i+\delta b_i^2,\\
 y_i&=\sqrt\delta\, b_i X_i+\xi_i ,
 \end{aligned}
\end{equation}
with independent standard scalar and $m$-vector Gaussian innovations. Only $y_i$ is observed. Under the null all $y_i$ are independent standard normals. A rule simulating a physical history ignores entries on dormant coordinates at the dates on which they were dormant, permanently.

\begin{lemma}[Column comparison]\label{le:column}
Every matrix procedure has a simulator using~\eqref{eq:grid} and independent coins. Its observable laws differ from the originals by $o(1)$ in total variation under both hypotheses. Under the alternative one can couple the two signed answers in~\eqref{eq:readout}, using the grid's $b_i$ on the right, with discrepancy $o_{\PP}(1)$. The bounds are uniform over procedures.
\end{lemma}
\begin{proof}
Represent the new spherical coordinate before a query by
\[
 \sqrt{\delta d(1-p_{\rm old})}\,g_0/\sqrt{g_0^2+H_0},
\]
where $\sqrt\delta\,g_0$ is the next unused entry of $U$ and $H_0$ an independent chi square with $d-\dim S_{\rm old}-1$ degrees of freedom. These pre-sampled normals are hidden. A physical procedure never uses an unused normal or an earlier auxiliary observation of it.

Use the standardized radial observation $a=(A-h)/\sqrt{2h}$. Given $g$ and the enlarged past it is the sum of $(H-h+1)/\sqrt{2h}$ and
\[
              \nu=(w^2-1)/\sqrt{2h}.
\]
Replace the first term by an independent standard normal. The one-step total variation cost is $O(h^{-1/2}\log^3 h)$, summable here with sum $o(1)$. Indeed on standardized arguments $|x|\le\log h$, Stirling's formula in the gamma density and the third-order remainder for $\log(1+y)$ give log density ratio $O((1+|x|^3)/\sqrt h)$ to a standard normal, including the scale change from $h-1$ to $h$. Both tails are smaller than any inverse power by the chi-square and Gaussian bounds. Conditional coupling of successive draws gives the stated cost. Reconstruct $A$ from $a$ in~\eqref{eq:exact}. At impossible lengths use any fixed continuation.

For this comparison keep all hidden normals and the $H_0$ draws on the record. Give each dormant slot an ignored independent unit-noise observation with mean $\sqrt\delta\,b U_j$, using the physical $b$ on that date. These draws can be appended without changing any physical choices. In the grid, split the $u$ component of $y_i$ into a diagonal and a radial observation by adding an independent standard normal contrast and taking the normalized sum and difference. Both means are $\sqrt\delta\,b_i^2/\sqrt2$. The transverse components give the other entries. Uniform residual directions come from coins. Thus the reported physical history on a common observation record is identical. In particular $u_i$ is fixed before the current observations and $g_i$.

Stop at a large fixed bound $R$ on the physical active norm, $P$ and $\|U\|$. Exit is uniformly rare by the energy bounds and $\E\|U\|^2=m\delta$. Except on an event of probability $o(1)$ all scalar normals used in the length and spherical formulas and all standardized centered chi squares are bounded by $O(\log d)$, by a union bound. The same holds for the new centered radial noise. On these records $p_S=\delta P+O_R(\delta^2)$, $h=d-O(T)$ and
\[
 A/d=1+O_R(\delta^{3/2}\log^2 d),\qquad
 \nu=\sqrt\delta\, b^2/\sqrt2+O_R(\delta\log^2 d).
\]
The cross term $2g\lambda\beta\sqrt{1-p_S}$ accounts for the larger error in the second estimate. The spherical coordinate differs from its reserved Gaussian entry by $O_R(\delta^{3/2}\log^2 d)$. Also
\[
 b'=\lambda(1-p_S)\sqrt{d/A}\,b+
          \sqrt{\delta(1-p_S)d/A}\,g
    =b+\delta(s_d-P)b+\sqrt\delta\,g+O_R(\delta^{3/2}\log^3 d).
\]
View the physical vector as having the unused entries of $U$ in dormant slots. On a common record the recursive errors in vector norm plus scalar error are multiplied by at most $1+C_R\delta$ per date, with the displayed additive errors. This uses the unit length of $u_i$ and Lipschitz bounds on the two drifts up to discrepancy one. Iteration gives maximal discrepancy $O_R(\sqrt\delta\log^3 d)=o(1)$, so the discrepancy stop is unnecessary on these records.

By~\eqref{eq:column} and the estimate for $\nu$, the squared norms of the resulting observation-mean differences sum to $o(1)$ for fixed $R$. This includes dormant slots since $\|U\|\le R$. For precision in applying~\eqref{eq:kl}, stop just before a conditional cost would take the sum over a deterministic $o(1)$ bound from these estimates, or at a state exit. Current $g$ is on the hidden record, and the test uses no current observation noise. Large earlier radial draws may trigger this stop on the next date. Its probability is small under the first law by the preceding bounds. Transfer the stopped laws, then let $R$ increase. The answer estimate follows by Cauchy--Schwarz in~\eqref{eq:readout}. Under the null the unshifted chi-square comparison alone suffices. The simulator uses the same features under either hypothesis.
\end{proof}
\section{Removing the initial vector}\label{sec:diffuse}

For $m$ comparable to $T$, the length of $U$ in~\eqref{eq:grid} need not vanish. Replacing it directly by zero in the observation drift can cost order one in conditional relative entropy. The following argument removes it \emph{after} integration.

\begin{lemma}[Diffuse initialization]\label{le:diffuse}
Let $m\delta$ and $T\delta$ be bounded. In~\eqref{eq:grid} allow arbitrary unit controls chosen from past observations and seed. Replacing $U$ by zero changes the joint law of the seed, hidden innovations $g_i$ and observations by $o(1)$ in total variation. The signed grid answers with the same rule for $q_i$ can be coupled to differ by $o_{\PP}(1)$.
\end{lemma}
\begin{proof}
For $R>1$, let $J_R$ project onto the Euclidean ball of radius $R$ and cap $P$ at $R$ in drift evaluations. Use the clipped argument $x=J_R(X-U)$ in place of $X-U$, and $v_0=J_R U$ in place of $U$. Thus the clipped state recursion for $X-U$ starts at zero and uses
\[
 b=u^\top(x+v_0),\quad
 (s_d-\min(P,R))bu,\quad b^2,\quad b(x+v_0)
\]
for the scalar projection, state drifts and observation drift respectively, without changing the additive noise. All coefficients are bounded and Lipschitz with constants depending only on $R$ and a bound for $s_d$. Write $Z,P^0$ for the clipped recursion with $U=0$ on the same record, $z_i=J_R Z_i$, $c_i=u_i^\top z_i$.

Under a reference with observations pure noise the entire design is independent of $U$. Therefore
\[
 \E_{\rm ref}\sum_i\delta |u_i^\top v_0|^2\le T\delta^2 .
\]
The clipped law relative to the reference on the augmented record including $U$ has bounded second moment of its likelihood, by bounded shift energy. The sum tends to zero in probability under the clipped law as well. The discrepancy $e_i=\|X_i-U-Z_i\|+|P_i-P_i^0|$ satisfies
\[
 e_{i+1}\le(1+C_R\delta)e_i+C_R\delta |u_i^\top v_0|,\qquad e_1=0 .
\]
Hence its maximum and $\sum_i\delta(b_i-c_i)^2$ vanish in probability by Cauchy--Schwarz and iteration. This also controls the signed reward. Replacing $b_i(x_i+v_0)$ in the observation drift by $c_i(z_i+v_0)$ costs $o(1)$ in total variation by~\eqref{eq:kl} and boundedness. Up to the tail $\PP(\|U\|>R)$ one can now use $c_i(z_i+U)$ instead.

Compare this last observation law after marginalizing $U$ to the clipped zero-start law. At a fixed record of seed, $g_i$ and observations put
\[
   A=\sum_i\delta c_i^2,\qquad
   M_*=\sum_i\sqrt\delta\,c_i(y_i-\sqrt\delta\,c_i z_i).
\]
The product of conditional density ratios for fixed $U$ is $\exp(U^\top M_*-A\|U\|^2/2)$. Adaptation causes no extra factor since each shift is determined before the corresponding noise is drawn. Integrating this expression over $U$ yields the density ratio
\begin{equation}\label{eq:mixture}
 (1+\delta A)^{-m/2}
        \exp\left(\frac{\delta\|M_*\|^2}{2(1+\delta A)}\right).
\end{equation}
Under the zero-start law the centered observations in $M_*$ are standard Gaussian innovations even given the seed and all hidden $g_i$. Thus $\E\|M_*\|^2=m\E A$ by martingale isometry. With $A\le C_R$ the expected negative log of~\eqref{eq:mixture} is at most
\[
 \frac{m\delta}2\E A-
 \frac{\delta}{2(1+\delta C_R)}\E\|M_*\|^2
           \ \le\ m\delta^2 C_R^2/2=o(1).
\]
This is relative entropy in the direction starting from the zero-start law. Pinsker now compares the marginal records on which the modified answer using $c_i$ is computed.

To remove clipping, the zero-start recursion before exit is tight uniformly in the following sense. For the stopped process started at zero (also for a start of bounded second moment), write $E_i=\|X_i\|^2$. Before exit with $\|X_i\|,P_i\le K$ and $P_i\ge0$,
\[
 \E_i E_{i+1}=E_i+\delta+
   \delta\{2(s_d-P_i)+\delta(s_d-P_i)^2\}b_i^2
       \le (1+C\delta)E_i+\delta
\]
for $\delta$ sufficiently small depending on $K$, with $C$ independent of $K$. Discount the stopped process as in Section~\ref{sec:exposure}. Its maximum is tight and $P$ is bounded by its initial value plus $T\delta$ times this maximum. Apply the same argument to the original start $U$ since $\E\|U\|^2=m\delta$ is bounded. The triangle inequality controls $X-U$. Taking $\delta\downarrow0$ first, then $R\to\infty$, finishes both comparisons.
\end{proof}
\section{Embedding and implementation}\label{sec:comparison}

\begin{lemma}[Changing clocks]\label{le:clock}
Embed the zero-start grid on $[0,t]$ with deterministic cell lengths $\ell_i>0$, $\max_i\ell_i\to0$ and $\max_i|\delta/\ell_i-1|\to0$. Turn $y_i$ into an observed increment $\sqrt{\ell_i}\,y_i$ and fill the cell with an independent Brownian bridge about the linear interpolation. Use $f=q_i/\sqrt{\ell_i}$ on that cell. For the same policy the grid and~\eqref{eq:control} have observation laws within $o(1)$ in total variation and signed answers differing by $o_{\PP}(1)$ in a coupling. The errors are uniform over the dimension and policies constant on cells. One may also start the grid at a state vanishing in probability, independent of future noises.
\end{lemma}
\begin{proof}
Write $a_i=\delta/\ell_i$. The grid is exactly the frozen-coefficient equation with state drift rates multiplied by $a_i$, hidden diffusion and observation drift by $\sqrt{a_i}$, and parameter $s_d$. The scalar innovation is the normalized hidden Brownian increment. Under constant drift the conditional bridge law is unchanged, so policies may read the entire observed path at cell boundaries. For the signed reward the frozen integrand is $\sqrt{a_i}\,b_i$.

Clip the state arguments at radius $R$ and use the same hidden Brownian motion and observation record for both equations. Work under the grid law. The mean squared movement from the start of a grid cell to any point of that cell is $O_R(\ell_i)$, since the noise has rank one. Put $\eta=\max_i|a_i-1|+|s_d-s|$. The expected squared maximal norm of the difference of the two additive noise integrals is bounded by $4\sum_i\ell_i(\sqrt{a_i}-1)^2$ by the martingale maximal inequality. For initial discrepancy bounded by $\eta_0$, let $F(w)$ be the expected squared maximal state error up to $w$. Cauchy--Schwarz in time and the common controls give
\[
   F(w)\le C_R\left(\eta_0^2+\eta^2+\max_i\ell_i+
                                     \int_0^w F(r)\,\dd r\right).
\]
The same bound applies to the expected integrated squared errors of the observation drifts and reward integrands. Gr\"onwall's inequality,~\eqref{eq:kl} and $\|f\|_2\le1$ give the comparison. Remove the bounds by the tightness estimates of Lemmas~\ref{le:energy} and~\ref{le:diffuse}, first restricting a random start to a ball of vanishing radius with probability tending to one. Under the null the matched observations are exactly Brownian.
\end{proof}

\lead{Upper bound.}
Apply Lemmas~\ref{le:column} and~\ref{le:diffuse}, then Lemma~\ref{le:clock} with equal lengths $t/T$. The simulator may use independent coins to split a scalar observation or to create a physical residual direction. It never sees a hidden innovation. Its $m=T$ and its partition are finite at every $d$, hence allowed in the same supremum. Lemma~\ref{le:small} transfers positive thresholds. For means, first truncate the squared answers and then use the uniform integrability from Section~\ref{sec:exposure} and Lemma~\ref{le:energy}. No moment bound on an untruncated Euler approximation is required. A level excess $o(1)$ can be removed by independent thinning at cost $o(1)$ in power since $p>0$.

\lead{Implementation.}
Fix an admissible $m$, partition and policy. Use the first $m$ queries on fresh directions perpendicular to the accumulated span. Each supplies one residual direction, so there are $m$ active axes. Ignore the initial features except for keeping this frame. Thereafter query the prescribed linear combination and send that abstract line to the new residual, preserving the isometry on its orthogonal complement. The transverse entries in~\eqref{eq:column} and the normalized sum of the diagonal and radial observations supply the $m$ observed coordinates. The residual itself is computed by projection off the current $S$.

Apply the very same column and initialization comparisons to this physical procedure. In the zero-start grid the first $m$ updates take vanishing time and give a state tending to zero in probability by the stopped second moment bound. Only the first $m$ axes are subsequently used. Allocate the remaining $T-m$ dates to the prescribed intervals in proportion to their lengths, with integer rounding. Subdivide each interval equally into the assigned cells. Their $\delta/\ell_i$ converge uniformly to one. Simulate the bridges by private randomness, so each decision sees its requested continuous history. At the end take
\[
                  q_i=\ell_i^{-1/2}\int_{\text{cell }i} f(r)\,\dd r
\]
on these queries, with zero coefficients on the initial ones. The squared coefficients sum to at most one by orthonormality of the normalized cell indicators. Complete to a unit vector outside the exposed span. Equation~\eqref{eq:readout} covers this completion, and projection of $f$ preserves its integral against the frozen integrand exactly. Lemma~\ref{le:clock} gives the desired performance, including null levels up to vanishing error. This proves the matching bounds for $t>0$.

\lead{Continuity and zero time.}
Rescale to $[0,1]$, observing $Y_{tr}/\sqrt t$ and using terminal function $\sqrt t f(tr)$. This changes the drift rates of the state by $t$ and multiplies the noise coefficient of $X$, the observation drift and the signed reward by $\sqrt t$. Comparing two such equations as in Lemma~\ref{le:clock}, now without cell error, gives uniform continuity of performance on compact parameter sets at $t>0$. Use Lemma~\ref{le:small} for moving thresholds and thinning for moving levels. Suprema inherit the bounds. As $t\downarrow0$, the drift in the energy equation is bounded above by $1+2s_+\|X\|^2$, giving $\E P_t=O(t^2)$. The observation drift has integrated squared norm tending to zero in expectation by Lemma~\ref{le:energy}. Thus testing power tends to $p$ by~\eqref{eq:kl} with localization as above. Comparing budgets with every fixed positive time and using monotonicity gives the $t=0$ limit. This finishes Theorem~\ref{th:limit}.
\section{Why more time always helps}\label{sec:strict}

Fix a policy up to $t\ge0$. We can enlarge its dimension by one, ignoring the extra observations. Use a fresh orthogonal axis throughout an added interval of length $0<H\le1$, ignoring any remaining time. Given the past including the hidden state, put $a=P_t$ and $\alpha=s-a$. On the new axis the state $Z$ starts at zero and satisfies
\[
  \dd Z=(\alpha-F_r)Z\,\dd r+\dd G,\qquad
  F_r=\int_0^r Z_w^2\,\dd w,\qquad
  y_r=F_r+W'_r,\qquad 0\le r\le H ,
\]
using fresh independent scalar Brownian motions. Write $F=F_H$. The distribution $\mu$ of $a$ depends on the old policy, but
\begin{equation}\label{eq:mu}
  \inf_\mu\mu[0,h]>0\quad(h>0),\qquad
  \sup_\mu\mu[x,\infty)\le e^{-c x^3}\quad(x\text{ large})
\end{equation}
by Lemmas~\ref{le:energy} and~\ref{le:small}.

\subsection{A test with the same size}

First use coins to bring the old null rejection probability to $p$. Under the alternative there is uniformly positive probability of old nonrejection with $a\le C$ for some fixed $C$, by the same lemmas. On this event the conditional chance of $F>1$ is bounded below by a positive constant. Indeed the reference Brownian chance is positive and the drift parameter varies over a compact interval.

Choose a large $l$. On old nonrejection, reject if $y_H>l$. On old rejection, cancel with independent probability $(1-p)\ph(l/\sqrt H)/p$, where $\ph$ is the standard normal upper tail. The level remains $p$. Since the new observation noise is independent of $F$ and the old record, the gain in power is at least
\[
 c_0\ph((l-1)/\sqrt H)-(1-p)\ph(l/\sqrt H)/p .
\]
This is strictly positive at a sufficiently large fixed $l$, by the Gaussian tail ratio. The same $l$ and lower bound work for every old test.

\subsection{When to discard the old estimate}

On the observable event
\[
  E_l=\left\{\sup_{0\le r\le H}|y_r-lr|<\eta_l\right\}
\]
use only the new interval, with $f_1(r)=\sqrt{2/H}\sin(\pi r/H)$. Otherwise retain the old estimate, extending its function by zero. We prove that radii $\eta_l>0$ can be chosen independently of the old policy so that
\begin{equation}\label{eq:gain}
 \sup_\mu\E[a\mid E_l]\longrightarrow0,\qquad
 \inf_\mu\PP\{\langle f_1,Z\rangle^2>K\mid E_l\}\longrightarrow1
 \qquad(l\to\infty)
\end{equation}
for every fixed $K>0$, with $\inf_\mu\PP(E_l)>0$ at each sufficiently large fixed $l$. The inner product is in $L^2[0,H]$. Since the old reward is bounded by $a$, Markov's inequality handles each positive threshold $z$ by taking $K=z$. For the mean take $K=1$. A sufficiently large fixed $l$ then gives a uniform positive gain. The rare event must favor both a small previous energy and a large new projection of coherent sign.

\lead{A density on the new interval.}
Under a reference with independent standard Brownian motions $Z,y$, put $e=Z_H$ and
\[
   G_\alpha(x)=-\alpha H/2-\alpha^2 x/2+\alpha x^2/2-x^3/6 .
\]
Conditional on $a$, the true joint log density relative to this reference is
\begin{equation}\label{eq:line}
  \ell_y=G_\alpha(F)+(\alpha-F)e^2/2
       +\tfrac12\int_0^H F_r\,\dd r+\int_0^H Z_r^2\,\dd y_r .
\end{equation}
Indeed integrate $(\alpha-F_r)Z_r\,\dd Z_r$ by parts. This produces $+\frac12\int Z_r^4\,\dd r$, canceled exactly by the observation likelihood cost. The hidden quadratic cost uses $\int(\alpha-F_r)^2\,\dd F_r$. The stopped likelihood formula extends to the whole interval by nonexplosion under both laws for each fixed $a$.

For a deterministic continuous path $y$ starting at zero, interpret the final term by
\begin{equation}\label{eq:ibp}
 e^2y_H-2\int_0^H y_r Z_r\,\dd Z_r-\int_0^H y_r\,\dd r .
\end{equation}
This version agrees almost surely under the product reference by zero cross variation and conditioning the stochastic integral sums. At the line $y_r=lr$ it equals $lF$.

For fixed $l$, averaging the density over reference observations in the tube converges as its radius decreases to zero to the line density $\exp(\ell_{l\cdot})$ in $L^1$ for $\mu(\dd a)$ times Wiener measure on $Z$, also with weight $1+a+F$, uniformly in $\mu$. Here are the bounds justifying the assertion. The log difference goes to zero in $L^2$ uniformly in the tube by~\eqref{eq:ibp} and It\^o isometry. For $\|y\|_\infty\le lH+1$ bound the coefficient of $e^2$ above by a constant $c_l\ge0$. Use $e^2=H+2\int Z\,\dd Z$ to get
\[
 \ell_y\le C_l+aH/2+C_l F+C_l F^2-F^3/6+
                    2\int_0^H(c_l-y_r)Z_r\,\dd Z_r .
\]
The final martingale has bracket at most $C_l F$. For any fixed positive multiple of the log, subtract the exponential martingale compensator at twice that multiple and use Cauchy--Schwarz. The added multiple of $F$ is absorbed by the cubic. This bounds the corresponding exponential moment using~\eqref{eq:mu}, also with polynomial weights. The log difference bound now gives the claimed weighted convergence. The line mass is uniformly positive for fixed $l$ by restricting $a,F,|e|$ to a large bounded set. Brownian support gives positive reference tube probability. Thus for each $l$ one can choose a radius so that normalized event probabilities and the mean of $a$ differ from the line quantities by at most $1/l$ uniformly. This argument uses positive-probability events throughout.

\lead{The old energy under the line density.}
Under the normalized line density $F\to\infty$ in probability uniformly. For each fixed $K$ the unnormalized mass on $F\le K$, even weighted by $1+a$, is at most $C_K e^{lK}$ by the preceding integrability bound at slope zero. The mass at $K+1<F<K+2$, with bounded $a,|e|$, is at least $c_K e^{l(K+1)}$ by Brownian support and~\eqref{eq:mu}. For fixed $Z$ the density factor relative to $a=0$ is
\[
       \exp\{-a J-a^2 F/2\},\qquad
       J=F^2/2-sF+e^2/2-H/2 .
\]
For large $F$, $J\ge F^2/3$. Compare the numerator of the conditional mean restricted to $a>h$ to the denominator restricted to $a\le h/2$. The ratio is at most
$\E_\mu[a]\exp(-h F^2/6)/\mu[0,h/2]$.
First take $F$ large, then $h$ small. This proves the first limit of~\eqref{eq:gain} and allows restriction to $0\le a\le1$ in proving the second.

\subsection{Concentration on the first sine}

We give the bounds uniformly in $0\le a\le1$. Set $x=\alpha+\sqrt{2l}$ and $J_l(w)=G_\alpha(w)+lw$. For $w\ge0$ and $l$ sufficiently large,
\begin{equation}\label{eq:cubic}
 J_l(x)-J_l(w)=(w-x)^2\left(\frac{x-\alpha}{2}+\frac{w-x}{6}\right)
                     \ge x(w-x)^2/4 .
\end{equation}
Remove the common factor $\exp(J_l(x))$ from the line density. Outside $|F-x|\le x/10$ its mass is $O(e^{-c x^3})$. For $F\ge\max(\alpha,0)$ this follows from~\eqref{eq:cubic}, the nonpositive endpoint term and $\int F_r\,\dd r\le HF$. On the remaining bounded range it follows from the slope-zero integral bound, since $J_l(x)$ grows as $x^3/3$ and $lF=O(x^2)$ there.

Under Wiener measure write $Z_r=(r/H)e+B_r$ with $B$ a Brownian bridge independent of $e\sim\N(0,H)$. Its independent sine coefficients have variances $\lambda_j=H^2/(j\pi)^2$ by diagonalizing the kernel $\min(r,w)-rw/H$ with Dirichlet boundary conditions. Write $\Pi$ for projection off $f_1$.

On the central range, if $\langle f_1,Z\rangle^2<F/4$, then $\|\Pi Z\|^2\ge 27x/40$. When $|e|\sqrt H>\sqrt x/20$, the endpoint term costs at least $c_H x^2$ in the exponent. Otherwise $\|\Pi B\|\ge 3\sqrt x/4$ by the triangle inequality. The exponential moment of $3\|\Pi B\|^2/(2\lambda_1)$ is finite since $\lambda_2=\lambda_1/4$ and the variances are summable. Thus the bad mass on this range is bounded by
\begin{equation}\label{eq:bridge}
  C_H\exp(11Hx/20)
     \left\{e^{-c_H x^2}+\exp(-27x/(32\lambda_1))\right\}.
\end{equation}

For a lower bound on total mass restrict to $|e|\le1/x$, $\|\Pi B\|\le1$, then choose the first bridge coefficient in the positive interval placing $F$ in $[x,x+1/x]$. The first two restrictions together cost a factor at least $c_H/x$. Given them the interval has length at least $c_H x^{-3/2}$ by taking square roots. The endpoint contribution to the first coefficient is $O_H(1/x)$, so the Gaussian density on this interval is at least $c_H e^{-x/(2\lambda_1)}$. Equation~\eqref{eq:cubic} and the endpoint bound show that the remaining weight is bounded below by a positive constant. Thus total mass is at least $c_H x^{-5/2}e^{-x/(2\lambda_1)}$. The ratio of~\eqref{eq:bridge} to this lower bound tends to zero since $H\le1$ and $11H/20<11/(32\lambda_1)$. This proves the second limit of~\eqref{eq:gain}. The improvement is uniform before taking suprema, proving Theorem~\ref{th:gains}.
\section{What a diverging budget buys}\label{sec:endpoint}

We finish the proof of Theorem~\ref{th:full}. Testing uses only a scalar control. For estimation we construct a polynomial approximation and compare posteriors by reflection.

\subsection{Testing on a single axis}

With $m=1,u=1$, the exponential martingale inequality in both signs gives $|N_r|\le C(\omega)+P_r$ simultaneously for all $r$ almost surely. By~\eqref{eq:energy}, $P_t\le\sqrt t+O_\omega(1)$. If $P_t\le(1-\eta)\sqrt t$ at arbitrarily large times for some $0<\eta<1$, then throughout $[(1-\eta/2)t,t]$ the same identity and monotonicity of $P$ give $X_r^2\ge c_\eta t$. This contradicts $P_t=\int_0^t X_r^2\,\dd r$. Thus $P_t/\sqrt t\to1$ almost surely and integration by parts gives
\[
       \int_1^t r^{-1/2}\,\dd P_r\sim\tfrac12\log t .
\]
Reject when $\int_1^t r^{-1/2}\,\dd Y_r>(\log t)/4$. The noise variance is $\log t$ under either law. Both errors vanish. Applying Theorem~\ref{th:limit} at arbitrarily large fixed times, or implementing the tests on a slowly growing sequence of times, proves consistency for $T/L\to\infty$. At bounded times Lemma~\ref{le:small} and Theorem~\ref{th:limit} rule out consistency, also along any bounded subsequence.

\subsection{The full-data decision}

\begin{lemma}[Spherical caps]\label{le:cap}
For density proportional to $\exp(v^\top D v)$ on the unit sphere, $D$ real symmetric, a leading eigenvector of $D$ maximizes $\PP(|q^\top v|>w)$ over unit $q$, simultaneously for $0<w<1$.
\end{lemma}
\begin{proof}
It suffices by symmetry to maximize the upper cap. Let $h=(I-qq^\top)Dq$. The derivative of its probability as $q$ moves with velocity $h$ is a positive multiple of
\[
 \int_{\|r\|=1,\ r\perp q}
     (h^\top r)\exp\{(1-w^2)r^\top D r+
                      2w\sqrt{1-w^2}\,h^\top r\}\,\dd r .
\]
Indeed slice at $q^\top v=w$ and use $v=wq+\sqrt{1-w^2}\,r$ there. The derivative of $q^\top v$ is $\sqrt{1-w^2}\,h^\top r$. The interior slice is regular and the density smooth. Pairing $r,-r$ proves nonnegativity. Along $q(\tau)=\exp(\tau D)q/\|\exp(\tau D)q\|$ the velocity is precisely $h$. The limit lies in the top eigenspace whenever the initial projection there is nonzero. Use continuity for the remaining starts and invariance within that eigenspace.
\end{proof}

Write $\theta_i$ for decreasing eigenvalues of $M$ and $e_i$ for corresponding unit eigenvectors. The posterior $\pi$ of $v$ given $M$ has the density in Lemma~\ref{le:cap} with $D=d\lambda M/2$ by the Gaussian likelihood. Hence $e_1$ is optimal for all our estimation criteria at every sufficiently large $d$. Its sign is immaterial.

\subsection{Spectral bounds on the required scale}

\begin{lemma}\label{le:form}
Let $w_i=L^2(2-\theta_i)$. Uniformly for bounded $s_d$,
\[
 \E w_1^2+\E[L^2(e_1^\top v)^4]=O(1),\qquad
 \#\{i:w_i\le x\}\le C_d(1+x_+)^{3/2}\quad(x\in\R)
\]
for a tight $C_d$. Also $\theta_d\ge-5$ with probability tending to one.
\end{lemma}
\begin{proof}
Tridiagonalize starting at $v$. Successively exposing the Gaussian column and rotating its residual to the next coordinate gives independent diagonal noises $\N(0,2/d)$ and off-diagonals $\chi_{d-i}/\sqrt d$ at positions $(i,i+1)$. Only the first diagonal has extra mean $\lambda$. Denote this tridiagonal by $A$. The last assertion follows from row sums and the Gaussian and chi tails.

For $x\in\R^d$ write $x_{d+1}=0$ and $V=\sum_{i=1}^d(x_{i+1}-x_i)^2$. We claim, for a nonnegative random $K_d$ bounded in $L^2$,
\begin{equation}\label{eq:form}
 x^\top(2I-A)x\ \ge\
     cV+c\sum_{i=1}^d(i/d)x_i^2-(K_d/L^2)\|x\|^2 .
\end{equation}
First replace the off-diagonals by their means $c_i\le\sqrt{1-i/d}$. Write $2c_i x_i x_{i+1}=c_i(x_i^2+x_{i+1}^2)-c_i(x_{i+1}-x_i)^2$. The row deficits give at least a constant times $i/d$ after separating out the first-site excess $(\lambda-1)x_1^2$. The first half of the differences has $c_i$ bounded below, and the remaining differences including the last are controlled by a constant times the potential there. For unit $x$ use $x_1^2\le2\sqrt V$ by telescoping to absorb the excess at cost $O(L^{-2})$.

Write $a_i,b_i$ for the centered diagonal and off-diagonal errors, with missing entries zero. Their contribution to the quadratic form of $A$ is
\[
  \sum_i(a_i+b_{i-1}+b_i)x_i^2-\sum_{i<d} b_i(x_{i+1}-x_i)^2 .
\]
For any fixed small $\eta>0$ the second term is bounded in magnitude by $\eta V$ except on an exponentially rare event by Gaussian concentration for chi variables. There $\max |b_i|\,V\le4\max |b_i|\,\|x\|^2$ has negligible scaled second moment with the event indicator.

Partition consecutive sites into blocks of sizes between $L/2$ and $2L$, numbered from zero. In block $j$ let $R_j$ be the maximum absolute partial sum from its start of $a_i+b_{i-1}+b_i$. For every fixed even $q\ge2$,
$\E R_j^q\le C_q(L/d)^{q/2}$ by separating the independent even and odd sublists and applying the martingale maximal moment bound to each. Each summand has $q$th absolute moment $O_q(d^{-q/2})$. If $y$ is the block vector and $\nabla y$ its internal differences, summation by parts bounds the first term on that block by
\[
 C R_j(L^{-1}\|y\|^2+\|y\|\,\|\nabla y\|)
 \le\eta\|\nabla y\|^2+C_\eta(R_j/L+R_j^2)\|y\|^2 .
\]
Indeed the last square is bounded by the average square plus the variation of the squares, which is at most $2\|y\|\|\nabla y\|$. After scaling by $L^2$, $Z_j=C_\eta(LR_j+L^2R_j^2)$ has uniformly bounded fourth moment. A fraction of the potential on block $j$ pays at least $c'j$ in those units. Thus $\max_j(Z_j-c'j)_+$ has bounded second moment, using $(Z_j-c'j)_+^2\le Z_j^4/(c'j)^2$ for $j\ge1$. This proves~\eqref{eq:form}.

For the opposite bound on the top location use a unit discrete sine on the first $\lfloor L\rfloor$ sites, with zero boundary values just outside. The constant off-diagonal quotient is $2-O(L^{-2})$ before the positive deformation. The loss in means is $O(L/d)$ since $\E\chi_k=\sqrt{k}+O(k^{-1/2})$ by the gamma ratio. The variance is $O(1/(Ld))$ by independence and the maximal squared entry. This and~\eqref{eq:form} give $\E w_1^2=O(1)$. In the same coupling increase $\lambda$ by $1/L$. Testing on the old leading unit vector gives
\[
    L(e_1^\top v)^2\le
      L^2\{\theta_1(\lambda+1/L)-\theta_1(\lambda)\},
\]
which proves the moment claim. Finally discard the crossing differences in~\eqref{eq:form}. On block $j$ the scaled potential starts at $c'j$ and the scaled free-end difference eigenvalues are bounded below by $c'k^2$, $k$ numbered from zero, by the cosine formula. Counting pairs with $c'(j+k^2)\le x+K_d$ and applying the variational principle gives the claimed bound.
\end{proof}

\subsection{A polynomial and a reflection}

By Lemmas~\ref{le:cap} and~\ref{le:form}, $L(q^\top v)^2$ is uniformly integrable over \emph{all} full-data procedures. We show that a vector $q$ with
\begin{equation}\label{eq:deficit}
             L^2(\theta_1-q^\top M q)=o_{\PP}(1)
\end{equation}
suffices even for total variation of the overlap law.

Orient $q$ so $q^\top e_1\le0$ for the analysis. Put $h=(e_1-q)/\|e_1-q\|$ and $J=I-2hh^\top$, which exchanges $e_1$ and $q$. Conditional on the matrix and coins, let $C_\pi=\E_\pi vv^\top$ and $A_*=\theta_1 I-M$. The two matrices are diagonal in the sample eigenbasis by sign symmetry, with $C_\pi\preceq m_1I$ for $m_1=\E_\pi(v^\top e_1)^2$ by Lemma~\ref{le:cap}. Expansion gives
\begin{align}
 \KL(\pi\Vert J_\#\pi)
 &=2d\lambda\{(h^\top C_\pi h)(h^\top A_* h)-h^\top C_\pi A_*h\}\nonumber\\
 &\le d\lambda m_1 q^\top A_*q=o_{\PP}(1).\label{eq:reflect}
\end{align}
Indeed the cross term is nonnegative and $\|e_1-q\|^2\ge2$. Also $Lm_1$ is tight by Lemma~\ref{le:form}. Pinsker's inequality and averaging the bounded conditional variation give the assertion. Uniform integrability then gives agreement of the scaled means.

To attain~\eqref{eq:deficit}, restrict first to $|w_1|,C_d\le C$ and $\theta_d\ge-5$, at arbitrarily high probability by choosing $C$ large. Fix $B>C+1$ and $m=\lfloor l L\rfloor$ for a large fixed $l$. Apply to an independent standard Gaussian vector the degree-$4m$ polynomial
\[
  \left[\frac1m\sum_{j=1}^m T_j\left(1+\frac{x-2+B/L^2}{8}\right)\right]^4
\]
and normalize, using $T_j$ for the first-kind Chebyshev polynomial. On $-C\le w_i\le B$ the bracket converges uniformly as $d\to\infty$ to
$\sinh(l r_i)/(l r_i)$, $r_i=\sqrt{(B-w_i)/4}$, interpreted continuously at zero. This follows by the hyperbolic cosine formula and a Riemann sum. The top bracket grows exponentially in $l$ in this iterated limit. For every fixed $\eta>0$, the ratios to it at $w_i\ge w_1+\eta$ in the compact interval tend uniformly to zero as $l\to\infty$.

For $w_i>B$ the argument lies in $[-1,1]$. The geometric sum of complex exponentials gives bracket magnitude at most $\min(1,C'/(l\sqrt{w_i-B}))$ for large $d$. The strip up to $B+1$ has bounded count. Beyond it the sum of eighth powers weighted by $w_i-w_1$ is $O_{B,C}(l^{-8})$ by dyadic summation, since the count grows at most as the $3/2$ power. Conditional on the spectrum, in the scaled Rayleigh deficit each weight is also multiplied by an independent squared normal. Bound the denominator below by the top term, excluding a small neighborhood of zero for its normal. The part at distance less than $\eta$ contributes at most $\eta$ to the ratio, and Markov's inequality controls the rest by the bounds just proved. Taking $C$ large, $\eta$ small and $l$ large gives~\eqref{eq:deficit} by a diagonal sequence with $4m\le T$ whenever $T/L\to\infty$. Only deterministic parameters and matrix products enter the procedure.

\lead{Existence of the endpoints.}
The finite-time values increase and are bounded by the full-data moment and probability bounds. Their limiting means and positive-threshold probabilities are positive by Theorem~\ref{th:gains}. For either objective write $g_d$ for its full-data optimum and $f_d(k)$ for its optimum at $\lfloor k L\rfloor$. For every $\eta>0$ there is an integer $K$ such that
\[
        0\le g_d-f_d(k)<\eta\qquad(d,k\ge K,\ k\text{ integral}).
\]
Otherwise we could select diverging dimensions and diverging $k$ violating the polynomial approximation just proved. Choose a fixed $k\ge K$ with its limiting control value within $\eta$ of the infinite-time limit. By Theorem~\ref{th:limit}, $f_d(k)$ is within $\eta$ of that control value for all large $d$. Thus $g_d$ converges to the same infinite-time limit. Conversely, any matching budget must eventually exceed each fixed multiple $k L$ because the control value at $k$ is strictly below that at $k+1$. This completes Theorem~\ref{th:full}.
\section{Scope of verification}\label{sec:scope}

The argument is analytical. The companion \href{https://github.com/joshnunley/critical-spike-queries/tree/v1.0.0}{\texttt{critical-spike-queries}} checks selected steps in Lean. These include the Gaussian integral and its entropy bound given one-step moment conditions, the cubic comparison in the fresh interval, the passage from uniform improvements to strict gains, and the endpoint argument given the two budget comparisons. The guide lists precise hypotheses. The stochastic constructions, random matrix estimates and their use to identify the optimal values rely on written proofs. No simulation or numerical approximation is a premise.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed extensively to developing and checking the mathematical arguments, drafting and revising the manuscript and implementing the Lean proofs. Model reviews are distinct from human checking.

\end{document}